\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{setspace}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\usepackage{xcolor}
\definecolor{ink}{HTML}{123851}
\definecolor{sea}{HTML}{006961}
\definecolor{muted}{HTML}{455769}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\title{Sharp Rates for One-Sample Matroid Prophets and Secretaries}
\author{Yutong Zhang and Yaoran Yang\\Sichuan University, China}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\norm}[2]{\left\lVert #1\right\rVert_{#2}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\bs}{\setminus}
\newcommand{\U}[1]{M^{(#1)}}
\newcommand{\EA}{\operatorname{EA}}
\newcommand{\botlabel}{\bot}
\newcommand{\eps}{\varepsilon}

\begin{document}
\maketitle

\begin{abstract}
An online selector may accept a set that is partitionable into $k$
independent sets of a finite matroid. For independent item values with
unknown distributions, one sample per item suffices for a prophet
guarantee of $1-O(k^{-1/2})$ against an adversary that sees the samples,
all realized values, and the selector's random bits before choosing the
arrival order. The benchmark is the ex ante relaxation. The same rate is
achieved in the matroid secretary problem under a uniformly random order,
with no dependence on the ground-set size. Both rates are tight up to
constant factors, already for a rank-one matroid. The proof combines
price-dependent capacity reservations, a sequential discrepancy bound
for matroid flats, and a repeated protection procedure for rare large
values.
\end{abstract}

\section{Introduction}

The $k$-fold union of a matroid allows an accepted set to be partitioned
into $k$ independent sets of the base matroid. We study online selection
under this constraint. In the prophet setting, item values are independent
but their distributions are unknown. One independent sample from each
distribution is revealed before the online phase.

The order adversary is almighty. It sees the sample, the realized value
vector, and the selector's random bits before choosing an arrival order.
The performance measure places the worst order inside the expectation.
This asks the algorithm to preserve value even when an order is chosen to
exploit the entire random instance.

For known distributions, Alon, Gravin, Pollner, Rubinstein, Wang,
Weinberg, and Zhang proved a $1-O(\sqrt{\log k/k})$ prophet guarantee and
asked whether the logarithmic factor can be removed
\cite[Theorem~2 and p.~4:4]{AGP}. Gujjar, Hua, Kleinberg, and Qiu
obtained a $1-O(\sqrt{\log n/k})$ secretary guarantee
\cite[Theorem~1.2]{GHKQ}. The results below remove the logarithmic factor
from both rates and remove the dependence on $n$ in the secretary bound.

The matroid prophet framework began with the known-distribution
guarantee of Kleinberg and Weinberg \cite{KW}. Limited-information
prophet inequalities use samples in place of distributional knowledge,
with reductions and contention-resolution methods developed by Azar,
Kleinberg, and Weinberg and by Feldman, Svensson, and Zenklusen
\cite{AKW,FSZ}. Recent results also sharpen the boundary cases relevant
here. OpenAI gives a one-sample constant guarantee for a single matroid
against an almighty ordering adversary, with an extremely small absolute
constant \cite{OAI}. We adapt its guarded-path certificate argument in
our safety analysis. Its theorem is stronger at one copy, while our
main contribution is the sharp asymptotic rate for the \(k\)-fold union.
Abdi, Banihashem, Hajiaghayi, Mittal, Huang, and
Singla obtain the optimal one-sample factor for a single matroid when
the arrival order is fixed independently of samples, values, and
algorithmic randomness \cite{ABHHMS}. Abdi, Banihashem, Hajiaghayi, and
Mittal prove the optimal one-half factor for known-distribution matroid
prophets against an almighty adversary \cite{ABHM}. These results address
single-matroid constraints or a different information pattern. The
theorems below concern the asymptotic loss as the number of matroid
copies grows, with one sample and an order chosen after the full
realization.

\begin{theorem}\label{thm:prophet}
There is an absolute constant $C$ and an online rule using one independent
sample $S_e$ from each unknown value distribution such that
\[
 \E_{S,V,R}\min_{\pi} V\bigl(A(S,V,R,\pi)\bigr)
       \geq \left(1-\frac{C}{\sqrt{k}}\right)\EA_k.
\]
The adversary may choose $\pi$ after seeing $S$, $V$, and the rule's
random seed $R$.
\end{theorem}

\begin{theorem}\label{thm:secretary}
There is an absolute constant $C$ such that, for every fixed nonnegative
weight vector $w$, an online rule in a uniformly random arrival order
satisfies
\[
 \E w(A)\geq\left(1-\frac{C}{\sqrt{k}}\right)W_k(w).
\]
The bound is independent of the ground-set size.
\end{theorem}

Both results follow from a fixed-weight split theorem.

\begin{theorem}\label{thm:half}
For every positive integer $u$, a selector with an independent fair split
of the labels into a sample $S$ and a live set $T$ can choose an online
set independent in $\U{u}$ such that, for every fixed nonnegative weight
vector $w$,
\[
 \E\min_{\pi}w(A)\geq
      \left(\frac12-\frac{C}{\sqrt{u}}\right)W_{2u}(w).
\]
\end{theorem}

The benchmark in the half-sample theorem is the optimum in twice the
online capacity. This accounts for the value fluctuation between the
sample and the live set. The proof keeps most of the live value by
separating labels whose weight is represented in the sample's density
profile from rare labels above that profile.

For represented values, capacity is reserved at every price threshold.
The rejection analysis is deterministic for each arrival order. Its only
random term is a discrepancy between independent sample and live labels.
A sequential covering argument controls this discrepancy even when the
visited labels depend on earlier split bits. Large values are handled
with extra matroid copies. Several independent sample tests identify
labels that are protected against every order, and three rounds reduce
the unresolved value to the required scale.

The prophet theorem follows by running the half-sample rule twice on
complementary partitions. The secretary theorem pairs each time interval
with an earlier interval of the same length. In each pair, conditional on
their union, the two halves form a fair split.

The $k^{-1/2}$ rate is sharp for both problems. A rank-one construction
with $2k$ labels has an $\Omega(\sqrt{k})$ unavoidable regret against a
benchmark of order $k$. The lower bounds and the complete proof are given
after the algorithmic analysis.

\section{Preliminaries and reductions}\label{sec:reduce}
For \(A,B\subseteq E\), put \(r(A\mid B)=r(A\cup B)-r(B)\).
We write \(\cl(B)=\{e:r(\{e\}\mid B)=0\}\). A flat is a closed set.
All closures and unadorned ranks are in the base matroid.
We remove loops throughout. Removing them from a uniformly random
permutation leaves a uniformly random permutation, or they may simply
be assigned weight zero and kept in the arrival clock.
For sets, \(A+B\) denotes their union, also when a summand is a singleton.

The matroid union theorem \cite{Edm,Sch} gives
\begin{equation}\label{eq:union}
 r_k(U)=\min_{F\subseteq E} \{ k r(F)+|U\bs F|\},\qquad
 I\in\mathcal I(\U{k})\ \Longleftrightarrow\
 |I\cap F|\le k r(F)\quad(F\subseteq E),
\end{equation}
where \(r_k\) is the rank in \(\U{k}\). One can restrict to flats
by closing \(F\). A vector \(x\in[0,1]^E\) satisfying \(x(F)\le k r(F)\)
also satisfies \(x(U)\le r_k(U)\), by the minimum formula.
Here \(x(F)=\sum_{e\in F}x_e\). Greedy selection in decreasing weight
order, breaking ties by a fixed label order, gives
\begin{equation}\label{eq:integrate}
 W_k(U)=\int_0^\infty r_k(\{e\in U:w_e>z\})\,dz .
\end{equation}
Indeed, greedy takes exactly the rank in every positive weight prefix.
Hence \(\sum_e w_e x_e\le W_k(w)\).
For \(E_j=\{e:2^{j-1}<w_e\le 2^j\}\), summing the geometric series or
integrating on \((2^{j-2},2^{j-1})\) gives
\begin{equation}\label{eq:dyads}
 \sum_j 2^j r_k(E_j)
 \le \sum_j 2^j r_k(\{e:w_e>2^{j-1}\})\le 4W_k(w).
\end{equation}
In any greedy scan a label enters precisely when it is outside the closure
of its predecessors in the relevant matroid. We consider only positive
labels unless specified otherwise.

For independent values $V=(V_e)_{e\in E}$, define the ex ante relaxation
by
\begin{equation}\label{eq:EA}
 \EA_k=\sup_g\left\{\sum_{e\in E}\E[V_e g_e(V_e)]\ \middle|\
   \sum_{e\in F}\E[g_e(V_e)]\leq k r(F)\quad(F\subseteq E)\right\},
\end{equation}
where each $g_e$ is a measurable map from $[0,\infty)$ to $[0,1]$.
The functions allow randomized fractional selection at atoms. Conditioning
an offline optimum on each item's value gives a feasible choice of $g$,
so $\EA_k\geq\E W_k(V)$.

\begin{lemma}\label[lemma]{lem:sample}
Let \(m\ge1\) be real and \(a\ge1\) integral with \(a\ge m-d\sqrt m\)
for a fixed \(d\ge0\). Suppose the pairs \((V_e,I_e)\) are independent
across \(e\), where \(V_e\ge0\) is integrable and \(I_e\in\{0,1\}\).
If \(\sum_{e\in F}\E I_e\le m r(F)\) for every \(F\), then
\[
  \E W_a\bigl((V_e I_e)_e\bigr)
  \ \ge\ (1-C_d/\sqrt m)\sum_e\E[V_e I_e].
\]
\end{lemma}
The proof, given at the end of \cref{sec:disc}, uses an independent
thinning and \eqref{eq:union}. We first give the reductions, so that
the role of the stronger benchmark in \cref{thm:half} is explicit.

\begin{proof}[Proof of \cref{thm:prophet} from \cref{thm:half,lem:sample}]
For \(k\ge2\) take \(u=\lfloor k/2\rfloor\) and a fair independent
partition \(E=L+R\) into disjoint parts. Use distinct seeds for the two
applications below. In the first application let
\[
 w^{(1)}_e=\begin{cases}S_e&e\in L,\\ V_e&e\in R,\end{cases}
 \qquad
 w^{(2)}_e=\begin{cases}V_e&e\in L,\\ S_e&e\in R.\end{cases}
\]
Run \cref{thm:half} on \(w^{(1)}\) with \(L\) sampled, and on \(w^{(2)}\)
with \(R\) sampled. Each real arrival goes to one rule. Together the
two outputs use at most \(2u\le k\) copies. For each fixed realization and
order the reward is at least the sum of the two separate minimum rewards
over live orders. Each vector individually has the law of \(V\) and is
independent of the partition, since this is true conditionally on every
partition. No independence between the two rewards is needed. Thus
\[
 \E\min_\pi V(A)\ \ge\ (1-O(u^{-1/2}))\,\E W_{2u}(V).
\]
For feasible \(g\) in \eqref{eq:EA} use independent auxiliary coins to
mark a label with probability \(g_e(V_e)\). By \cref{lem:sample} with
\(m=k\) and \(a=2u\), the expected offline value on marked labels is at
least \((1-O(k^{-1/2}))\sum_e\E[V_e g_e(V_e)]\).
Take the supremum. As throughout the paper, bounded values of the
capacity parameter can be covered by increasing the absolute constant
and using the empty output.
\end{proof}

\begin{proof}[Proof of \cref{thm:secretary} from \cref{thm:half,lem:sample}]
Give labels independent uniform times in \((0,1]\). This is implemented
online by drawing \(n\) uniform times independently of the input
permutation and assigning their order statistics to the arrivals.
For \(p=2^{-i}\), \(i\ge1\), use the past \((0,p]\) as the sample for
the live interval \((p,2p]\). Use \(u_p=\lfloor pk\rfloor\) copies in
this interval. Ignore intervals with \(pk<2\), retaining their data as
history. The intervals are disjoint and \(\sum_p u_p\le k\).

Conditional on the labels \(U\) in \((0,2p]\), each independently goes
to one of the two halves with equal probability. We apply \cref{thm:half}
to the vector with zero weights outside \(U\). The rule does not need
to know \(U\) in advance. Missing zero labels may be assigned arbitrary
split bits and ignored. Its expected reward on this interval is at least
\((1/2-C/\sqrt{u_p})\E W_{2u_p}(U)\). For a fixed optimum \(I^*\) in
\(\U{k}\), take \(I_e=\ind_{\{e\in U\cap I^*\}}\) in \cref{lem:sample},
with \(m=2pk\), \(a=2u_p\) and \(d=2\). This gives
\[
  \E W_{2u_p}(U)\ \ge\ 2p(1-O((pk)^{-1/2}))W_k(w).
\]
Using nonnegativity whenever a lower bound is negative, the combined
guarantee on the interval is \(p(1-O((pk)^{-1/2}))W_k(w)\).
The ignored intervals have total length \(O(1/k)\) and
\(\sum_{i\ge1}\sqrt{2^{-i}}<\infty\). Summing proves the theorem.
The argument also permits an adversary to reorder arrivals within each
interval after seeing all interval memberships, weights and seeds,
provided earlier intervals are used only through their labeled sets.
\end{proof}

\section{Discrepancy for adaptively visited flats}\label{sec:disc}

The ordinary-item analysis uses a uniform bound for a sequence of labels
whose next member may depend on earlier random signs. The set of labels
whose discrepancy is measured may also be chosen after the whole sequence
is known. We first prove a bound for traces of matroid flats.

Let $\sigma_t$ be independent fair signs and let
$X_t\in E\cup\{\botlabel\}$ be determined by the signs before time $t$
and an independent seed. The symbol $\botlabel$ belongs to no set. For
nested flats $D\subseteq C$, write $F=C\bs D$ and set
\[
 m(F)=\sum_{t=1}^N\ind_{\{X_t\in F\}},
 \qquad
 \Delta(F)=\sum_{t=1}^N\sigma_t\ind_{\{X_t\in F\}}.
\]

\begin{lemma}\label[lemma]{lem:cover}
For $N\geq1$, integer $h\geq1$, and real $0<q\leq N$, there is a law
$\mu_{h,q}$ on predictable binary rules, independent of the signs, such
that for every sign path and every flat $C$ of rank at most $h$,
\[
 \mu_{h,q}\{v:d(v,\ind_C)\leq q\}
 \geq \exp[-C_0h\log(eN/q)].
\]
Here $d(v,w)=\sum_{t=1}^N(v_t-w_t)^2$, and $C_0$ is an absolute
constant.
\end{lemma}

\begin{proof}
Independently mark the time slots with probability
$p=\min\{1,8h/q\}$. A rule is specified by choosing a subset of at most
$h$ marked slots. It stores $X_t$ at the chosen slots and predicts
membership in the closure of the stored labels. The law first draws the
marked slots and then chooses uniformly among all subsets of size at most
$h$.

Fix a path and a flat $C$. Among marked slots, consider the subset that
stores a label in $C$ whenever it increases the rank of the labels already
stored from $C$. It has size at most $h$ and makes no false-positive
predictions. If $p<1$, at most $h$ rank-increasing visits can be left
unmarked, and $q>8h$. With probability at least $1/2$, there are
at most $q/2$ such misses and at most $4pN$ marked slots. For any such
mark set, the number of possible chosen subsets is at most
\[
 \sum_{i=0}^{\min\{h,4pN\}}\binom{4pN}{i}
 \leq \exp\bigl(O(h\log(eN/q))\bigr).
\]
If $p=1$, there are no misses and the same counting bound applies. Thus
the stated law assigns at least the required mass to rules within
distance $q/2$ of $\ind_C$. Apply this construction independently to
$C$ and $D$, and predict $C\bs D$ by $v^C_t(1-v^D_t)$. The errors are
contained in the union of the errors for $C$ and $D$.
\end{proof}

\begin{lemma}\label[lemma]{lem:local}
For $1\leq m\leq N$ and integer $h\geq1$, define
\[
 Z_{h,m}=\sup_{\substack{D\subseteq C,\ C,D\text{ flats}\\
                         r(C)\leq h,\ m(C\bs D)\leq m}}
             |\Delta(C\bs D)|.
\]
Then
\[
 \norm{Z_{h,m}}{16}\leq C_1\sqrt{mh\log(eN/m)}
\]
for an absolute constant $C_1$.
\end{lemma}

\begin{proof}
Set $q_i=m2^{-i}$ and stop at the first $I$ such that $q_I<1$. Let
$\mu_0$ put all its mass on the zero rule, and for $i\geq1$ use the law
from \cref{lem:cover}. For a fixed trace $f$ under consideration, let
$A_i=\{v:d(v,f)\leq q_i\}$. The cover bound gives
$\mu_i(A_i)\geq e^{-L_i}$, where
$L_i=C_0h\log(eN/q_i)$ for $i\geq1$ and $L_0=0$. At the final scale,
all rules in $A_I$ agree with $f$ on the path.

For fixed predictable rules $v,w$, iterating
$\cosh(x)\leq e^{x^2/2}$ gives
\[
 \E\exp\left(\theta\sum_t\sigma_t(v_t-w_t)
                   -\frac{\theta^2}{2}d(v,w)\right)\leq1.
\]
This also holds after integrating over $\mu_i\times\mu_{i-1}$. For
each $i$, Markov's inequality and a union bound imply that, except on an
event of probability at most $e^{-x-2i-2}$, both signs of $\theta_i$
give an integral at most $e^{x+2i+2}$. On the intersection of these
events, restrict the two laws to $A_i$ and $A_{i-1}$. Their masses cost
at most the factor $e^{L_i+L_{i-1}}$, and their pairwise distance is at
most $q_i+q_{i-1}$. Jensen's inequality yields
\[
 \left|\sum_t\sigma_t(\bar v_{i,t}-\bar v_{i-1,t})\right|
 \leq \frac{B_i}{\theta_i}
       +\frac{\theta_i}{2}(q_i+q_{i-1}),
 \qquad B_i=x+2i+2+L_i+L_{i-1},
\]
where $\bar v_i$ is the conditional mean rule on the path. Taking
$\theta_i=\sqrt{2B_i/(q_i+q_{i-1})}$ and telescoping from zero to $f$
gives, simultaneously for all admissible traces,
\[
 Z_{h,m}\leq C_2\sum_{i\geq1}
       \sqrt{m2^{-i}\bigl(x+h\log(eN/m)+hi\bigr)}
 \leq C_3\sqrt{m\bigl(x+h\log(eN/m)\bigr)}.
\]
The exceptional probability is at most $e^{-x}$. Integrating this tail
proves the sixteenth-moment estimate.
\end{proof}

\begin{lemma}\label[lemma]{lem:offset}
For $a,\lambda>0$,
\begin{equation}\label{eq:offset}
 \left\|\sup_{D\subseteq C,\ C,D\text{ flats}}
   \pos{\Delta(C\bs D)-a r(C)-\lambda m(C\bs D)}\right\|_2
 \leq C_4\frac{N}{a^2\lambda}
\end{equation}
for an absolute constant $C_4$.
\end{lemma}

\begin{proof}
Group traces into ranges $m/2<m(F)\leq m$ for dyadic
$m=N,N/2,\ldots$ down to the last $m\geq1$, and
$h/2<r(C)\leq h$ for dyadic $h=1,2,4,\ldots$. For a fixed pair of
ranges, put $t=(ah+\lambda m)/2$. The positive excess is bounded by
$(Z_{h,m}-t)_+$. Since $(z-t)_+\leq z^4/t^3$ for $z\geq0$, Hölder's
inequality and \cref{lem:local} give
\[
 \norm{(Z_{h,m}-t)_+}{2}
 \leq \frac{\norm{Z_{h,m}}{16}^4}{t^3}
 \leq C_5\frac{m^2h^2\log^2(eN/m)}{(ah+\lambda m)^3}.
\]
Sum these bounds by the triangle inequality in $L^2$. Splitting the
dyadic sum over $h$ at $h=\lambda m/a$ gives
\[
 \sum_h\frac{h^2}{(ah+\lambda m)^3}
       \leq \frac{C_6}{a^2\lambda m}.
\]
The remaining sum is bounded by
$C_7(a^2\lambda)^{-1}\sum_m m\log^2(eN/m)$, which is at most
$C_8N/(a^2\lambda)$ over dyadic $m$.
\end{proof}

Define $\psi(b,v)=b^{-2}+vb^{-3}$.

\begin{lemma}\label[lemma]{lem:stop}
Suppose a scan continues for a random number $\nu$ of opportunities,
with continuation decided before the next fair sign. Assume it has at
most $D_0\geq1$ negative signs. Let $N_-(F)$ count negative visits to
$F$. For all $b,v>0$,
\begin{equation}\label{eq:stop}
 \E\sup_{\substack{F=C\bs D,\ D\subseteq C\text{ flats}\\
                       N_-(F)\leq v r(C)}}
       \pos{\Delta(F)-b r(C)}
 \leq C_9D_0\psi(b,v).
\end{equation}
The supremum may be restricted further after the path is observed.
\end{lemma}

\begin{proof}
Pad the scan with $\botlabel$ after it stops. For a fixed horizon $N$,
\cref{lem:offset} bounds the $L^2$ norm of the penalized supremum by
$C N/(a^2\lambda)$. Use horizons $N_i=4D_0 2^i$. On
$N_{i-1}<\nu\leq N_i$, the event implies at most $D_0$ negative signs
among the first $N_{i-1}$ opportunities. Its probability is at most
$e^{-N_{i-1}/16}$. Cauchy--Schwarz and summation over $i$ show that the
expected penalized supremum on the stopped scan is at most
$C D_0/(a^2\lambda)$.

For a trace with $N_-(F)\leq v r(C)$, use
$m(F)=\Delta(F)+2N_-(F)$ and set
$a=b/2$, $\lambda=\min\{1/4,b/(8v)\}$. Then
\[
 \Delta(F)-a r(C)-\lambda m(F)
 \geq (1-\lambda)\bigl(\Delta(F)-b r(C)\bigr).
\]
The choice of $a,\lambda$ gives
$1/(a^2\lambda)=O(b^{-2}+vb^{-3})$, proving the claim.
\end{proof}

\begin{lemma}\label[lemma]{lem:ind}
Let $R$ contain independent labels with inclusion probabilities $p_e$.
Write $p(F)=\sum_{e\in F}p_e$. For any fixed family of differences
$F=C\bs D$ of nested flats satisfying $p(F)\leq v r(C)$,
\begin{equation}\label{eq:ind}
 \E\sup_F\pos{R(F)-p(F)-b r(C)}
 \leq C_{10}p(E)\psi(b,v),
 \qquad b,v>0.
\end{equation}
\end{lemma}

\begin{proof}
Take an independent copy $R'$ and set
$\eta=\min\{1,b/(2v)\}$. Since $\eta p(F)\leq b r(C)/2$, Jensen's
inequality bounds the left side by
\[
 \E\sup_F\pos{R(F)-(1+\eta)R'(F)-b r(C)/2}.
\]
Condition on the disagreement set of $R$ and $R'$. The orientations of
its members are independent fair signs. Agreements contribute
nonpositively, and each disagreement contributes
$(1+\eta/2)\sigma-\eta/2$. After division by $1+\eta/2$, apply
\cref{lem:offset} with
$a=b/(2+\eta)$ and $\lambda=\eta/(2+\eta)$. The resulting bound is
$O(|R\mathbin{\triangle}R'|\psi(b,v))$. Finally,
$\E|R\mathbin{\triangle}R'|\leq2p(E)$.
\end{proof}

\begin{proof}[Proof of \cref{lem:sample}]
It suffices to consider $m>(d+2)^2$, since otherwise the claim follows
from nonnegativity after increasing $C_d$. Independently retain each
marked label with probability
\[
  \theta=1-\frac{d+1}{\sqrt m}.
\]
For $z\geq0$, let $R_z$ be the retained marked labels with $V_e>z$,
and put $p_z(F)=\E|R_z\cap F|$. Then
\[
 p_z(F)\leq \theta m r(F)
       \leq (a-\sqrt m)r(F),
 \qquad p_z(F)\leq m r(F).
\]
The first inequality uses $a\geq m-d\sqrt m$ and the definition of
$\theta$. By the union rank formula and \cref{lem:ind} with
$b=\sqrt m$ and $v=m$,
\[
 \E\bigl[|R_z|-r_a(R_z)\bigr]
   =\E\max_{F\text{ flat}}\{|R_z\cap F|-a r(F)\}
   \leq C\frac{p_z(E)}{\sqrt m}.
\]
Indeed, $|R_z\cap F|-a r(F)\leq
|R_z\cap F|-p_z(F)-\sqrt m r(F)$, and
$\psi(\sqrt m,m)=O(m^{-1/2})$. Integrating over $z$ and using
\eqref{eq:integrate} gives
\[
 \E W_a((V_e\widetilde I_e)_e)
 \geq \left(\theta-\frac{C\theta}{\sqrt m}\right)
       \sum_e\E[V_e I_e]
 \geq \left(1-\frac{C_d}{\sqrt m}\right)
       \sum_e\E[V_e I_e].
\]
Here $\widetilde I_e$ denotes independent thinning of the marked
indicator $I_e$. Thinning can only decrease the optimum, so the unthinned
expected optimum is at least this large.
\end{proof}

\section{Reserving capacity across prices}\label{sec:medium}

We now fix \(w\) in \cref{thm:half}. Write \(u\) for the online
capacity and choose
\begin{equation}\label{eq:params}
\begin{gathered}
J=\ceil{\sqrt u},\qquad L=\ceil{\log_2 u},\qquad
\rho=7/8,\qquad d_i=J\rho^i\quad(0\le i\le L),\\
B=16\sum_{i=0}^L d_i,\qquad a=\floor{u-J-B}.
\end{gathered}
\end{equation}
We assume \(u\) is sufficiently large, so \(a\ge1\).
In particular \(B\le128J\), \(a=u-O(\sqrt u)\), and \(16d_L\ge2\).
The \(J\) copies set aside for the high values will be used in
\cref{sec:tail}.

\subsection{Candidates and the density chain}
Let \(S'\) be greedy on the sample \(S\) in \(\U{a}\).
A positive live label \(e\in T\) is a candidate if greedy on \(S+e\)
in \(\U{a}\) takes \(e\). Denote the candidates by \(T'\).
This test uses only \(S\) and the label being considered.
Conditioning on the sample status of all predecessors of \(e\) shows
\begin{equation}\label{eq:swap}
 \E w(T')=\E w(S')\ \ge\
       (1/2-O(u^{-1/2}))W_{2u}(w).
\end{equation}
For the inequality apply \cref{lem:sample} to the sample indicators on a
fixed optimum in \(\U{2u}\) with \(m=u\). We also have
\(w(S')\le W_{2u}(w)\) pointwise.

Use \(y_e=w_e\ind_{\{e\in S'\}}\), and for integer \(g\) let
\(H_g\) be the inclusion-wise largest maximizer of
\begin{equation}\label{eq:density}
      y(A)-u2^{g-1}r(A),\qquad A\subseteq E.
\end{equation}
More generally we use this definition for any nonnegative vector \(y\).
The maximizers of a supermodular function are closed under union and
intersection. Closing a set cannot decrease the objective, so the
largest maximizer is a flat. These flats are decreasing in \(g\).
Indeed if \(P,Q\) maximize at penalties \(t<t'\), respectively,
comparison with \(P+Q,P\cap Q\) gives
\[
 t'\,[r(Q)-r(P\cap Q)]\le y(Q\bs P)
 \le t\,[r(P+Q)-r(P)] .
\]
Submodularity forces \(Q\subseteq\cl(P)=P\) for the largest
maximizers. The chain is eventually empty as \(g\to+\infty\), and
eventually equals \(\cl(\operatorname{supp}y)\) as \(g\to-\infty\).
Let \(D_g=H_g\bs H_{g+1}\). Optimality against \(H_{g+1}\) and
against \(H_{g+1}+Z\), respectively, yields
\begin{align}
 \sum_g2^g r(H_g)
  &=2\sum_g2^g\bigl(r(H_g)-r(H_{g+1})\bigr)
   \ \le\ 4y(E)/u, \label{eq:densitycost}\\
 y(Z)&\le u2^g r(Z\mid H_{g+1})\qquad(Z\subseteq D_g).
 \label{eq:denslocal}
\end{align}

A candidate in bin \(j\), of weight in \((2^{j-1},2^j]\), is
\emph{ordinary} if it belongs to \(H_{j-L}\), and is called a
\emph{tail candidate} otherwise. Every member of \(S'\) in bin \(j\)
is ordinary since its weight is greater than \(u2^{j-L-1}\), the
maximum rank cost of adjoining one element. In fact all predecessors
of any such price in \(S'\) belong to \(H_{j-L}\). For a tail candidate
\(e\), writing \(S_{\succ e}\) for the sample labels of higher priority,
we obtain
\begin{equation}\label{eq:tail-span}
   e\notin\cl(S_{\succ e}).
\end{equation}
To see this, greedy's selected predecessors span \(S_{\succ e}\) in
\(\U{a}\), and also in \(M\). Indeed, a label outside the base closure
of a partitionable set can be added to any of its \(a\) independent
parts. Thus \(S_{\succ e}\subseteq H_{j-L}\). This implication is
the only property of the tail that the later algorithm needs.

\subsection{The rule for ordinary candidates}
We give a deterministic argument in terms of reference vectors \(p_j\)
and disjoint sets \(R_j\) of ordinary arrivals. In the half-sample problem
\(p_j\) is the indicator of \(S'\cap E_j\), and
\(R_j=T'\cap E_j\cap H_{j-L}\). We only require
\begin{equation}\label{eq:ref}
 p_j\ge0,\quad\operatorname{supp}p_j\subseteq H_{j-L},\quad
 \sum_j p_j(F)\le a r(F),\qquad
 \sum_j 2^{j-1}p_j(F)\le y(F)\quad(F\subseteq E).
\end{equation}
Here and below the nonzero data occupy finitely many bins.
For a set \(F\) define
\[
 \ell_g(F)=r(F)-r(F\mid H_g),\qquad
 \delta_g(F)=\ell_g(F)-\ell_{g+1}(F)\ge0,\qquad
 b_j(F)=16\sum_{i=0}^L d_i\delta_{j-i}(F).
\]
The following choice of capacity is central:
\begin{align}
 c_h(F)&=(u-J)r(F)-\sum_{j>h}b_j(F)\notag\\
       &=(u-J-B)r(F)+16\sum_{i=0}^L d_i r(F\mid H_{h-i+1}).
       \label{eq:capacity}
\end{align}
The second equality telescopes. It makes \(c_h\) a nonnegative linear
combination of rank functions, hence monotone and submodular. It is
unchanged when \(F\) is replaced by \(\cl(F)\). Keeping the original
rank as a common constraint allows arbitrary dependencies between the
density blocks.

Let \(A_j\) be the accepted sets so far and, for a set of labels \(Z\),
write \(Z(F)=|Z\cap F|\). For every integer \(h\) and set \(F\) maintain
\begin{equation}\label{eq:slack}
  f_h(F)=c_h(F)-\sum_{j>h}p_j(F)-\sum_{j\le h} A_j(F)\ \ge\ 0 .
\end{equation}
Accept an ordinary candidate exactly when adding it preserves all
inequalities. Initially these hold by \eqref{eq:ref} and \(c_h\ge a r\).
At sufficiently large \(h\) they imply feasibility in \(\U{u-J}\)
by \eqref{eq:union}. They can be checked on flats since closing a set
can only decrease its slack. The reference vectors stay fixed.

\begin{lemma}\label[lemma]{lem:det}
With the final sets \(A_j\), for every order,
\begin{align}
 \sum_j w(R_j\bs A_j)
 &\le \sum_j 2^j r(H_{j+1})
   + 2\sum_j2^j \max_{F\in\mathcal F}
      \left\{ R_j(F)-p_j(F)-\tfrac12 b_j(F)\right\}.
 \label{eq:charge}
\end{align}
\end{lemma}

\begin{proof}
Fix a bin \(j\). A rejected label \(e\) has a witness \((h,F)\)
with \(h\ge j\), \(F\) a flat containing \(e\), and \(f_h(F)<1\).
This strict inequality persists to the end because acceptance only
decreases the slack. Use final slacks and choose one witness per rejection.

Process these witnesses in decreasing order of \(h\), starting with
the empty flat. If the witnessed label already belongs to the current
flat, skip that witness. Otherwise join its flat to the current flat by
taking the closure of their union. Write \(U_h\) for the flat obtained
after all witnesses of index at least \(h\), and \(m_h\) for the number
of joins at \(h\). Above the largest chosen index take \(U_h=\varnothing\).
Submodularity and nonnegativity of \(f_h\), and its behavior under
closure, imply
\[
 f_h(U_h)\le f_h(U_{h+1})+m_h .
\]
Indeed each join adds at most the slack of its witness. Further,
\[
 f_{h-1}(U_h)=f_h(U_h)+(A_h-p_h)(U_h)-b_h(U_h).
\]
Summing down through \(h=j\), using \(f_{j-1}(U_j)\ge0\), gives
\[
 0\le\sum_{h\ge j}m_h+\sum_{h\ge j}\{(A_h-p_h)(U_h)-b_h(U_h)\}.
\]
All rejected labels of bin \(j\) lie in \(U_j\), so replacing \(A_h\)
by \(R_h\) on the right increases it by at least \(|R_j\bs A_j|\).

Each actual join contributes a new label outside the flat of all earlier
joins. These labels are independent and belong to \(U_j\cap H_{j-L}\).
Consequently
\begin{align*}
 \sum_{h\ge j}m_h
 &\le r(U_j\cap H_{j-L})\le\ell_{j-L}(U_j)\\
 &\le \sum_{i=0}^L \delta_{j-i}(U_j)+r(H_{j+1})
 \le \tfrac12 b_j(U_j)+r(H_{j+1}).
\end{align*}
Here \(\ell_g(F)\ge r(F\cap H_g)\) by submodularity.
Use half the buffer at each index, maximize over flats,
multiply by \(2^j\), and sum over \(j\). The maxima are nonnegative
by the empty flat, and \(\sum_{j\le h}2^j=2^{h+1}\).
This gives \eqref{eq:charge}.
\end{proof}

\subsection{Paying for each discrepancy}\label{sec:pay}
For every flat \(F\),
\begin{equation}\label{eq:buffer}
 \sum_{i=0}^L d_i r(F\cap H_{j-i})
          \le \tfrac12 b_j(F)+8Jr(H_{j+1}).
\end{equation}
Indeed, replace \(r(F\cap H_{j-i})\) by \(\ell_{j-i}(F)\), expand this
as \(\ell_{j+1}(F)+\sum_{t=0}^i\delta_{j-t}(F)\), and use
\(\sum_{i\ge t}d_i\le8d_t\), with the sum ending at \(L\).
Partition \(F\cap H_{j-L}\) into \(F\cap H_{j+1}\) and
\[
 F\cap D_{j-i}=(F\cap H_{j-i})\bs(F\cap H_{j-i+1}),
                   \qquad 0\le i\le L .
\]
For these differences the reference count is bounded by
\begin{equation}\label{eq:localv}
 p_j(F\cap D_{j-i})\le v_i r(F\cap H_{j-i}),
      \qquad v_i=2u\,2^{-i},
\end{equation}
by \eqref{eq:ref} and \eqref{eq:denslocal}.
For \(F\cap H_{j+1}\) use \(p_j(F\cap H_{j+1})\le u r(F\cap H_{j+1})\).
The outer and inner sets are flats even when the chain itself is random.

For each \(j\), let \(Z_j(b,v)\) be the supremum of
\(\pos{R_j(C\bs D)-p_j(C\bs D)-b r(C)}\) over pairs of nested flats
with \(p_j(C\bs D)\le v r(C)\). By \eqref{eq:buffer} the maximum in
\eqref{eq:charge} is at most
\begin{equation}\label{eq:decomp}
  9Jr(H_{j+1})+Z_j(J,u)+\sum_{i=0}^L Z_j(d_i,v_i).
\end{equation}
We allowed one further \(Jr(H_{j+1})\) for the first piece.
Crucially,
\begin{equation}\label{eq:sumpsi}
 \psi(J,u)+\sum_{i=0}^L\psi(d_i,v_i)=O(u^{-1/2}).
\end{equation}
The terms \(v_i/d_i^3\) form a geometric series with ratio
\(1/(2\rho^3)<1\) and first term at most \(2/\sqrt u\).
The sum of \(d_i^{-2}\) is \(O(u^{-1}\rho^{-2L})=O(u^{-1/2})\)
since \(\rho^{-2}<\sqrt2\).

\begin{lemma}\label[lemma]{lem:medium}
In the half-sample problem the expected maximum, over orders, of the
ordinary candidate weight lost by \eqref{eq:slack} is
\(O(W_{2u}(w)/\sqrt u)\).
\end{lemma}

\begin{proof}
For analysis, scan bin \(j\) in decreasing priority after exposing the
sample on higher bins. Visit a label if it is outside the closure in
\(\U{a}\) of earlier sample labels. The decision to visit precedes its
fair sign, positive for \(T\), negative for \(S\). A skipped label cannot
change that closure, even if it is sampled. Thus the next visit is
predictable in the sequence of signs on visits, and this sequence can
be generated from fresh fair signs up to its stopping time.
The negative visits are exactly \(S'\cap E_j\), and the positive visits
are \(T'\cap E_j\). There are at most \(r_a(E_j)\) negatives. Bins of
rank zero can be dropped.

For an arbitrary difference of flats the positive count dominates
\(R_j(C\bs D)\) since we only discarded tail candidates. Negative counts
agree with \(p_j\). The class constraint in \cref{lem:stop} is exactly
the one in \(Z_j(b,v)\). Thus \(\E Z_j(b,v)\lesssim r_a(E_j)\psi(b,v)\).
This bound holds without conditioning on the density chain, which can
depend on every sign in the scan.
Now apply \eqref{eq:decomp}--\eqref{eq:sumpsi} in \eqref{eq:charge}.
The rank terms with \(H_{j+1}\) cost \(O(J w(S')/u)\)
by \eqref{eq:densitycost}, while \eqref{eq:dyads} bounds
\(\sum_j 2^j r_a(E_j)\) by \(4W_{2u}(w)\).
All bounds hold simultaneously for every live order.
\end{proof}

\section{Selecting high values with a small number of copies}\label{sec:tail}

For a live label \(e\), being outside \(\cl(S_{\succ e})\) can be tested
upon arrival. However, many lower labels that pass this test may together
prevent a high label from entering. We prove a selection result that
allows the selector to spend \(J\) copies on this problem alone.

\begin{lemma}\label[lemma]{lem:tail}
In the fair split of \cref{thm:half}, put
\[
  U_*=\{e\in T:w_e>0,\ e\notin\cl(S_{\succ e})\}.
\]
There is a rule using \(\U{J}\) that, for every fixed \(w\), satisfies
\[
  \E\max_\pi w(U_*\bs A)\ \lesssim\ W_1(w)/J .
\]
One may restrict the attempted arrivals to any subset of \(U_*\)
recognizable on arrival and count only losses from that subset.
\end{lemma}

We first analyze a random experiment on a fixed candidate set, where a
pass certifies selection against every test-set order. We then simulate
the experiment from the single sample and use its outcomes to assign
candidates to three rounds. A round is a choice of which copies a label
may use, independent of its position in the arrival order.

\subsection{One experiment on a fixed set}\label{sec:trial}
Let \(G\) be any fixed set of positive labels, \(G_i=G\cap E_i\).
Take integers \(\kappa\ge2,\ s\ge\kappa,\ l\ge1\) and a rate
\(0<\alpha\le 1/2\). Draw three independent subsets \(D,C,Z\) of \(G\),
each by independent marks of rate \(\alpha\). They provide density data,
guards and test labels, respectively. Split the price bins into \(l\)
classes by their indices modulo \(l\). Process each class separately.
All references to earlier or later bins in the construction are within
one class, in \emph{increasing} order of weight. The order here describes
a computation from marked data.

For a set \(P\) let \(Q_i(P)\) be the largest maximizer of
\[
 |D\cap G_i\cap A|-\kappa r(A),\qquad A\supseteq P .
\]
It is a flat containing \(P\) and is increasing in \(P\).
Indeed, for \(P\subseteq P'\), intersect the two maximizing sets
for the smaller problem and take their union for the larger problem.
Optimality and supermodularity imply that both new sets are optimal,
so the largest maximizer for \(P'\) contains the one for \(P\).
Further,
\begin{equation}\label{eq:Qlocal}
 |D\cap G_i\cap (Z'\bs Q_i(P))|\le \kappa r(Z'\mid Q_i(P))
                       \qquad(Z'\subseteq E).
\end{equation}
This follows by adjoining \(Z'\). The flat \(Q_i(P)\) is spanned by
\(P\) and the density labels it contains, since otherwise replacing
it by their span would improve its objective.

\paragraph{Paths.}
Use an auxiliary integer coordinate \(t\), unrelated to arrival time.
Start with \(F_{\rm init}(t)=\varnothing\) for \(t<0\) and \(F_{\rm init}(t)=E\) for
\(t\ge0\).
In bin \(i\), let \(F_{<i}\) denote the path from the previous bin
or the initial path. Set
\[
 a_i=-(n+5)\bigl(1+\#\{j<i:j\equiv i\pmod l,\ D\cap G_j\ne\varnothing\}\bigr).
\]
Define the nominal path \(X_i\) and the path after adjoining guards by
\begin{equation}\label{eq:paths}
 X_i(t)=
 \begin{cases}
 Q_i(F_{<i}(t)) &t\ge a_i,\\
 F_{<i}(t) &t<a_i ,
 \end{cases}
 \qquad
 F_i(t)=\cl\bigl(X_i(t)+(C\cap G_i\cap X_i(t+1))\bigr).
\end{equation}
Let \(F_{\rm end}\) denote the final path in the class. By induction,
all paths increase in \(t\), equal \(E\) for \(t\ge0\), and
\begin{equation}\label{eq:nest}
 F_{<i}(t)\subseteq X_i(t)\subseteq F_i(t)\subseteq X_i(t+1).
\end{equation}
A bin with \(D\cap G_i=\varnothing\) can move the first nonempty
coordinate earlier by at most one. A bin with density marks can first
introduce labels at \(a_i\), and its guards can move that coordinate
to \(a_i-1\). Since there are at most \(n\) nonempty bins, the gap
\(n+5\) ensures \(F_{<i}(a_i+1)=\varnothing\) and
\[
 X_i(t)=\varnothing\quad(t<a_i),\qquad
 X_i(a_i)=X_i(a_i+1)=Q_i(\varnothing).
\]
These conclusions also hold for a bin inserted only to query a label.
The schedule uses only bins with density marks. A bin without density
marks or guards does not alter any path.

For \(e\in G_i\) write \(b(e)=\min\{t:e\in X_i(t)\}\) for its
\emph{birth}. A label is eligible if \(b(e)\ge a_i+2\), equivalently
if \(e\notin Q_i(\varnothing)\). For each integer \(b\) define
\[
 B_b=F_{\rm end}(b-3),\qquad
 Z_b=\{e\in Z:b(e)=b\}.
\]
The test set here includes every tested label in the class with this birth,
even if it is ineligible. Let \(W_b^*\) be the largest maximizer of
\begin{equation}\label{eq:Wtest}
           |Z_b\cap A|-s r(A),\qquad A\supseteq B_b .
\end{equation}
For a query at \(e\in G\), include \(e\) in the test set, even if its
independent \(Z\)-mark is zero. The label \emph{passes} if it is eligible
and lies outside the resulting \(W_{b(e)}^*\). Equivalently, compute
the same test in the original product experiment and define
\begin{align*}
 q_e(G)&=\PP(e\text{ passes in the original test}\mid e\in Z),\\
 q_e^0(G)&=\PP(e\text{ passes in the original test}\mid
                      e\in Z,\ e\notin D,\ e\notin C).
\end{align*}
The first is the query probability with the focal \(D,C\) marks drawn
normally. The second also forces the queried label's two path marks to
zero, as will happen for a live label. A focal density mark can alter
the birth and a focal guard can alter the final base, so the two
probabilities are kept separate.

\begin{lemma}\label[lemma]{lem:cert}
For each \(b\) accept greedily in \((M/B_b)^{(s)}\) within
\(F_{\rm end}(b)\). Every passing member of \(Z_b\) is accepted whenever
attempted, for every order and every subset of attempts from \(Z_b\).
All layers of a given \(b\bmod 3\) together use at most \(s\) copies
of \(M\).
\end{lemma}
\begin{proof}
Every such label lies in \(F_{\rm end}(b)\) by \eqref{eq:nest}.
If the earlier accepted subset \(I\) prevents adding \(e\), there is
a flat \(A\supseteq B_b+e\) with \(|I\cap A|=s r(A\mid B_b)\)
by \eqref{eq:union} in the contraction. Since
\(|I\cap A\cap W_b^*|\le s r(A\cap W_b^*\mid B_b)\),
at least \(s r(A\mid W_b^*)\) tested labels are in \(A\bs W_b^*\),
by submodularity. Adjoining \(A\) to \(W_b^*\) does not decrease its
objective, so maximality forces \(e\in W_b^*\). This contradicts the
pass. For feasibility, partition the output of each layer into \(s\)
parts independent over \(B_b\). For a fixed part index, concatenate
layers in increasing \(b\) three units apart. All earlier labels lie
in the current base \(B_b\), so this concatenation is independent in
\(M\). This is a feasibility argument for any interleaving of arrivals.
\end{proof}

\subsection{Which labels have low pass probability?}
Fix a focal bin \(i\) in a class and let \(O_i\) be the union of the
higher bins of \(G\) in that class. For \(b\ge a_i+2\) put
\begin{equation}\label{eq:VP}
 \begin{gathered}
 K_b=\{f\in Z:\ f\text{ is in a lower bin of the class},\ b(f)=b\},\\
 P_b=F_{<i}(b-2)+K_b,\qquad V_b=Q_i(P_b).
 \end{gathered}
\end{equation}
Lower labels of birth \(b\) belong to \(F_{<i}(b)\), hence
\begin{equation}\label{eq:sandwich}
  X_i(b-2)\ \subseteq\ V_b\ \subseteq\ X_i(b).
\end{equation}
Call \(e\in G_i\) safe if it is eligible and \(e\notin V_{b(e)}\).
The next lemma is the part of the guarded path method \cite[Section 4]{OAI}
we need. Its proof in \cref{app:guard} treats the schedule in
\eqref{eq:paths} and all bins, including those with no density data.

\begin{lemma}\label[lemma]{lem:safe}
Condition on \(D\). For every \(e\in G_i\bs Q_i(\varnothing)\), the
probability of safety given \(e\in Z\) is at least \(c=2^{-13}\).
\end{lemma}

Safety refers only to the lower competitors and the density operation.
The following estimate accounts for all other obstacles to a pass.
\begin{lemma}\label[lemma]{lem:poor}
For fixed \(G\),
\begin{align}
 \sum_{e\in G:q_e(G)<c/2} w_e
 &\le 2\E\sum_i 2^i |G_i\cap Q_i(\varnothing)| \notag\\
 &\quad+\frac{C_1}{\alpha^2}
       \left(\frac{\kappa}{s}
             +\kappa\,2^{-l}+\frac{\log(e\kappa)}{\kappa}\right)w(G).
 \label{eq:poor}
\end{align}
\end{lemma}

\begin{proof}
We first work with one common draw of \(D,C,Z\), without inserting
any extra label. Only at the last step do we condition on marks of
a queried label.
Let \(N_i=|G_i|\). For \(b\ge a_i+2\), define
\[
 Y_b=\{e\in G_i:b(e)=b\}\cap (W_b^*\bs V_b).
\]
Every safe tested label failing its test belongs to \(Y_b\).
We will control these sets for one residue \(b\bmod3\) at a time.

\paragraph{Rank budget.}
All additions from higher bins lie in the span of their incoming paths
and \(O_i\). Also \(F_i(b-3)\subseteq X_i(b-2)\). It follows that
\[
 B_b\subseteq L_b:=\cl(V_b+O_i).
\]
Compare \(W_b^*\) to \(W_b^*\cap L_b\) in \eqref{eq:Wtest}.
By submodularity and since all lower tests of birth \(b\) are in \(V_b\),
\[
 s r(W_b^*\mid L_b)
 \le s\bigl(r(W_b^*)-r(W_b^*\cap L_b)\bigr)
 \le |Z_b\cap(W_b^*\bs L_b)|
 \le |\{e\in G_i:b(e)=b\}|.
\]
Now
\[
 r(Y_b\mid V_b)=r(Y_b\mid L_b)
                  +r(O_i\mid V_b)-r(O_i\mid V_b+Y_b).
\]
Since \(V_b+Y_b\subseteq X_i(b)\subseteq V_{b+3}\), the differences
telescope, giving
\begin{equation}\label{eq:witness-budget}
 \sum_{b\ {\rm in\ residue}}r(Y_b\mid V_b)\le N_i/s+|O_i|.
\end{equation}
The three-unit spacing makes these rank increments telescope.

\paragraph{Converting rank to counts.}
If \(|O_i|\ge N_i/\kappa\), just bound the number of such labels by
\(N_i\le\kappa|O_i|\). Otherwise the budget in
\eqref{eq:witness-budget} is at most \(2N_i/\kappa\).
Enlarge the union of the \(Y_b\) in this residue to
\[
 Y=\bigcup_b G_i\cap\bigl(\cl(V_b+Y_b)\bs V_b\bigr).
\]
These differences are disjoint by \eqref{eq:sandwich}. Therefore
\begin{equation}\label{eq:densitycount}
 |D\cap Y|\le\kappa (N_i/s+|O_i|)
\end{equation}
by \eqref{eq:Qlocal}. Since \(Y\) depends on \(D\), we next place every
possible \(Y\) in a fixed family and count that family.

Condition on all marks outside \(G_i\). Then \(a_i\) and the increasing
sequence \(P_b\) in this residue are fixed. The following construction
places every possible \(Y\) in a fixed family of cardinality at most
\(\exp(C_2 N_i\log(e\kappa)/\kappa)\).
At each endpoint, first list \(P_b\) as old occurrences with mark zero.
Insert generators of \(V_b\) over \(P_b+V_{b-3}\) with mark zero
(use the empty previous flat initially), and then a basis of \(Y_b\)
over \(V_b\) with mark one. End with a fixed listing of \(E\) with mark
zero. Only the inserted occurrences are movable. The previous witness
labels are in \(V_b\), so the span after each of the two insertions is
exactly \(V_b\) and then \(\cl(V_b+Y_b)\). Hence \(Y\) consists of the
members of \(G_i\) first spanned at a mark one.

The first type of generators can be taken from \(D\cap G_i\cap V_b\).
By comparing \(V_b\) to \(P_b+V_{b-3}\) in its maximization,
\[
 \kappa r(V_b\mid P_b+V_{b-3})
      \le |D\cap G_i\cap(V_b\bs V_{b-3})|.
\]
There are at most \(N_i/\kappa\) such generators in total.
The other generators number at most \(2N_i/\kappa\) by
\eqref{eq:witness-budget}. Each type uses a subset of \(G_i\) without
repetition. Choose the two subsets, and apply the marked pivot bound
of \cref{lem:pivots} to their occurrences. The binomial sum bound
\(\sum_{j\le t}\binom Nj\le(eN/t)^t\) for \(1\le t\le N\)
gives the claimed family size. The total number of movable occurrences
is at most \(3N_i/\kappa\le N_i/4\), since \(\kappa\ge12\). Thus both
the choices of the two generator subsets and the factor in
\cref{lem:pivots}, including \(4^t\), contribute
\(\exp(O(N_i\log(e\kappa)/\kappa))\).
If a budget rounds down to zero its choices contribute a factor one.
All insertion positions and orders are included.

For any fixed family member \(Y'\), independence of the density marks
within \(G_i\) gives
\[
 \E\exp\{\alpha |Y'|/2-|D\cap Y'|\}
  =\bigl[e^{\alpha/2}(1-\alpha+\alpha e^{-1})\bigr]^{|Y'|}\le1 .
\]
Taking the sum over the family and using Jensen's inequality for the
actual \(Y\), then \eqref{eq:densitycount}, yields
\begin{equation}\label{eq:ycount}
 \E\sum_{b\ge a_i+2}|Y_b|
   \ \lesssim\ \frac{1}{\alpha}
      \left(\kappa N_i/s+\kappa |O_i|
                      +N_i\log(e\kappa)/\kappa\right).
\end{equation}
We summed the three residue bounds and included the trivial case above.
Only endpoints up to zero are needed.

\paragraph{Weight.}
For \(q_e(G)\), the conditioning event is \(L_e=\{e\in Z\}\),
of probability \(\alpha\).
Given \(D\), safety uses only guard and test marks in lower bins.
Thus \cref{lem:safe} gives conditional safety probability at least
\(c\) on eligibility, even given \(L_e\). Moreover
\(\PP(e\in Q_i(\varnothing)\mid L_e)=\PP(e\in Q_i(\varnothing))\),
since \(D\) and \(Z\) are independent.
Let \(Y(i)\) denote the union of the \(Y_b\) in the focal bin.
Under \(L_e\) a safe failure implies \(e\in Y(i)\). Hence
\[
 q_e(G)\ \ge\ c\bigl(1-\PP(e\in Q_i(\varnothing))\bigr)
                -\frac1\alpha\PP(e\in Y(i)).
\]
For \(q_e(G)<c/2\), move terms to bound \(c/2\) by the two losses.
Multiply by \(w_e\), sum and use \eqref{eq:ycount}. Finally,
\[
 \sum_i2^i N_i\le 2w(G),\qquad
 \sum_i 2^i |O_i|\le \frac{2^{-l}}{1-2^{-l}}\sum_j2^j N_j.
\]
The latter inequality sums the lower bins in each price class
for each fixed higher label. This proves \eqref{eq:poor}.
\end{proof}

\begin{remark}\label[remark]{rem:live}
The estimate \eqref{eq:poor} also holds with \(q_e^0(G)\) in place
of \(q_e(G)\), up to a change in \(C_1\). Take
\(L_e=\{e\in Z,\ e\notin C,\ e\notin D\}\). Given \(D\), safety
still uses only lower-bin guard and test marks. Removing the density
mark of \(e\) cannot increase its chance of being in \(Q_i(\varnothing)\),
since it decreases the objective exactly for sets containing \(e\).
In bounding the probability of a safe failure by a multiple of
\(\PP(e\in Y(i))\), use \(1/\PP(L_e)\le4/\alpha\).
All counting arguments still use the same unconditioned experiment.
\end{remark}

\subsection{Three rounds using one sample}\label{sec:rounds}
We now prove \cref{lem:tail}. We specify a joint distribution on the
split and all auxiliary marks, then describe its online implementation.
The extra masks below are choices of labels in the given sample.
They require no additional observations of a label's weight.

\paragraph{The initial candidate set.}
Choose \(H\) by independent marks of rate \(1/4\). It will be a subset
of \(S\). Define
\[
 G^0=\{e\in E\bs H:w_e>0,\ e\notin\cl(H_{\succ e})\}.
\]
It contains \(U_*\). The chance of meeting the span test is independent
of a label's own \(H\)-bit. Comparing with greedy on \(H\) gives
\begin{equation}\label{eq:Gweight}
 \E w(G^0)=3\E W_1(H)\le3W_1(w).
\end{equation}
All sets \(G\) in our rounds will be subsets of \(G^0\).
For a fixed \(H\) define the following common bound on the first term
in \eqref{eq:poor}:
\[
 {\cal B}(H)=2\sum_i2^i\max_{F\in\mathcal F}
      \bigl\{|G^0\cap E_i\cap F|-\kappa r(F)/2\bigr\}.
\]
For \(A=Q_i(\varnothing)\) the maximizing objective is nonnegative,
so \(\kappa r(A)\le |G_i\cap A|\). Thus for every \(G\subseteq G^0\)
and every density mask,
\begin{equation}\label{eq:baseline}
 \sum_i2^i|G_i\cap Q_i(\varnothing)|\le{\cal B}(H),
 \qquad
 \E{\cal B}(H)\ \lesssim\ W_1(w)/\kappa^2 .
\end{equation}
To verify the expectation, independently mark each label outside \(H\)
with probability \(1/3\), forming \(T_0\). Conditional on \(H\),
\(|G^0\cap E_i\cap F|\) is three times the expected count of
\(G^0\cap T_0\cap E_i\cap F\). By Jensen's inequality we can bound the
expected maximum by three times the expected maximum for this latter
count with penalty \(\kappa r(F)/6\). Conditional on \(H+T_0\), its
labels split fairly. Scan in decreasing priority in bin \(i\) as in
\cref{lem:medium}, now in \(M\), after exposing higher bins. Positive
visits give precisely the new count, and negative visits in \(F\) number
at most \(r(F)\). Hence the penalized count is at most
\(\Delta(F)-(\kappa/6-1)r(F)\).
For \(\kappa\ge12\) use \cref{lem:stop} with \(v=1\),
\(D_0=r(E_i)\) and \(b=\kappa/6-1\), omitting empty bins.
Sum by \eqref{eq:dyads}. For bounded \(\kappa\) use \eqref{eq:Gweight}.

\paragraph{Parameters.}
Use three rounds with \(m\) probes and \(m\) selection trials each. With
\(c\) from \cref{lem:safe}, take
\begin{equation}\label{eq:paramtrial}
 \begin{gathered}
 m=\ceil{128c^{-1}\ceil{\log_2(2J)}},\qquad q=100m,\qquad
 \alpha=1/q,\qquad l=\ceil{5\log_2 J},\\
 \kappa=\floor{\sqrt J},\qquad s=\floor{J/(9mql)} .
 \end{gathered}
\end{equation}
We treat sufficiently large \(J\), so \(s\ge\kappa\ge12\).
For smaller \(J\) we can reject all targets in this lemma since
\(\E w(U_*)\le3W_1(w)\) by \eqref{eq:Gweight}.
We have \(s=\Omega(J/\log^3 J)\), and
\begin{equation}\label{eq:rate}
 \frac1{\alpha^2}\left(
   \frac{\kappa}{s}+\kappa 2^{-l}+\frac{\log(e\kappa)}{\kappa}\right)
   =O(\log^5(2J)/\sqrt J)=O(J^{-1/3}).
\end{equation}

\paragraph{The masks.}
Conditional on \(H\), independently for each label outside \(H\)
draw the following independent masks, all of rate \(\alpha\).
\begin{itemize}
\item In each probe draw \(D,C,Z\).
\item In each selection trial draw \(D,C\). In place of \(Z\), color
each label independently and uniformly with one of \(q\) colors,
independently in each trial and independently of all masks.
\end{itemize}
The union of the masks (excluding colors) has probability
\(\gamma=1-(1-\alpha)^{15m}\le 15m/q<1/3\) per label outside \(H\).
Place all these marked labels in \(S\), together with \(H\).
For each remaining label add it to \(S\) independently with probability
\((1/3-\gamma)/(1-\gamma)\). This yields an independent fair split
since \(1/4+(3/4)(1/3)=1/2\).

Equivalently, given the fair sample \(S\), include each of its labels in
\(H\) with probability \(1/2\). For each label of \(S\bs H\), with
probability \(3\gamma\) use a product mask vector conditioned to be
nonzero, and otherwise use all zeros. All mask bits outside \(S\)
are zero. Draw colors independently. These are precisely the conditional
laws by the preceding construction. The proof uses the first description
and never conditions on \(S\) when asserting independence between trials.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\sffamily\small,>=Latex,
   box/.style={draw=ink!65,rounded corners=3pt,align=center,
    fill=ink!4,minimum height=11mm,inner xsep=7pt},
   strong/.style={box,draw=sea,fill=sea!6},
   line/.style={->,ink,semithick}]
\node[box] (g) at (0,0) {\(G\)\\current labels};
\node[strong] (probe) at (3.4,0) {\(m\) sample probes\\test each label};
\node[box] (ret) at (7.5,0) {assigned to\\this round};
\node[strong] (trial) at (11.4,0) {\(m\) selection trials\\first feasible trial};
\node[box] (next) at (3.4,-1.7) {next round with\\remaining labels};
\draw[line] (g)--(probe);
\draw[line] (probe)--node[above,font=\scriptsize]{\(\ge cm/4\)}(ret);
\draw[line] (ret)--(trial);
\draw[line] (probe)--node[right,font=\scriptsize]{\(<cm/4\)}(next);
\node[anchor=west,align=left,text=muted,font=\sffamily\footnotesize] at (5.7,-1.7)
   {Each probe uses three sample masks.\\Each selection trial uses two masks and a color.};
\end{tikzpicture}
\caption{A round for large values. The test for a label needs only its
weight and the marked sample data. The selector can therefore compute
its round when it arrives.}
\label{fig:round}
\end{figure}

\paragraph{The online rule.}
Start with \(G=G^0\). In each round restrict that round's masks and
colors to \(G\). For each \(e\in G\) count its passes in the \(m\)
probes, using \(Z+e\) and keeping the probe's \(D,C\) as drawn.
This convention applies to sample labels as well. If the count
is at least \(cm/4\), assign the label to this round. The set for the
next round consists of the unassigned labels. Freeze all these tests
before selection, in the sense that they use no earlier live decisions.
Labels still unassigned after the third round are dropped.

For an attempted label assigned to a round, try that round's \(m\)
selection trials in order. Within a trial use its price class, its color,
and its birth \(b\) under the trial's paths on the \emph{whole} current
\(G\). Maintain a set \(I\) of past acceptances separately for every
round, trial, class, color and birth. If the label is eligible, the
only remaining test in this trial is
\begin{equation}\label{eq:online-trial}
       e\notin B_b,\qquad
       I+e\in\mathcal I((M/B_b)^{(s)}).
\end{equation}
Upon success insert it in this \(I\) and finish processing it. If
no trial succeeds, reject it. In particular, a selection trial
never computes \(W_b^*\). It may accept labels that would fail the
test on all labels of their color.
There are three round indices, \(m\) trials, \(l\) price classes, \(q\)
colors and three residues for \(b\). By \cref{lem:cert} the total capacity
is at most \(9mqls\le J\). A probe makes no acceptance and consumes no
capacity.

\paragraph{Available information.}
Membership in \(G^0\) can be evaluated from \(H\) and a queried weight.
Inductively assume membership in \(G\) is evaluable for every observed
label. A probe requires only the \(G\)-members of its three masks
and the queried label itself. The sets \(Z_b\) in a probe can be found
from these data. A real trial only needs the paths constructed from its
two observed masks, the incoming label and past acceptances. Its full
test set of similarly colored labels is used only in the analysis.
Unmarked bins leave the path unchanged and do not enter the schedule.
Thus the next membership test remains evaluable. More explicitly,
in each round first compute the paths from the current marked sample
labels, before removing anyone assigned by this round's probes.
For each probe, store its test marks grouped by price class and
birth. A query recomputes \eqref{eq:Wtest} for only the relevant
group with \(e\) adjoined. This determines all marked labels needed
for the next round. For an incoming live label, use these same stored
data in order, stopping when its assignment is determined. A label marked in a later
round can still be included in the conceptual \(G\) of an earlier
round. The sets \(G\) never exclude labels on the basis of their
eventual membership in \(S\bs H\).

\paragraph{Analysis for live labels.}
Fix a label \(e\) and condition on \(e\in T\), on \(H\), and on all
probe outcomes from earlier rounds that do not use \(e\). The masks of
\(e\) are then zero, while the masks of every other label retain their
product law. Thus the \(m\) probe outcomes for \(e\) are independent
Bernoulli variables with parameter \(q_e^0(G)\). Conditional on its
color, each of the \(m\) selection trials has the same parameter,
independently of the probes and of the other trials. A passing trial
guarantees acceptance whenever \(e\) is attempted, for every order, by
\cref{lem:cert}. This uses the test set with \(e\) inserted, which is
exactly the online operation.

For the analysis, let \(B^t\) consist of labels assigned in round \(t\)
whose full color classes have no passing trial, including labels never
offered to the selector. Pointwise, for every split,
seed and order, the missed targets lie in
\[
                G^3+B^1+B^2+B^3.
\]
Here \(G^t\) is the remainder after round \(t\). We sum per-label
probabilities conditional on \(e\in T\), rather than treating the
whole live set as a product experiment.

For a fixed label of pass probability \(x=q_e^0(G)\), elementary
binomial tails give the following bounds:
\begin{itemize}
\item If \(x<c/8\), the chance of assignment is at most \(e^{-cm/24}\),
by comparison with mean \(cm/8\) and a factor-two upper tail.
\item If \(x\ge c/8\), the chance that no real trial passes is at most
\(e^{-cm/8}\).
\item If \(x\ge c/2\), the chance of remaining unassigned is at most
\(e^{-cm/16}\), by the half-mean lower tail.
\end{itemize}
All are at most \(J^{-1}\) by \eqref{eq:paramtrial}. Summing the first
two bounds over \(e\in T\cap G^{t-1}\) shows that the expected missed
live weight assigned in this round is at most
\(J^{-1}\E w(T\cap G^{t-1})\leq3W_1(w)/J\), using \eqref{eq:Gweight}.
This estimate is independent of the arrival order.

It remains to bound the total candidate weight left after three rounds.
Condition on \(H\) and the complete probe history through round \(t-1\).
Then \(G=G^{t-1}\) is fixed. Under the first joint sampling construction,
the current-round masks are still independent product masks of rate
\(\alpha\). For each \(e\in G\), inserting \(e\) in a probe test gives
pass probability \(q_e(G)\). Its \(m\) probe outcomes are independent.
The \(q_e(G)<c/2\) labels have total weight at most
\(2{\cal B}(H)+\eps_0w(G)\) by \cref{lem:poor}, \eqref{eq:baseline}, and
\eqref{eq:rate}, where \(\eps_0=O(J^{-1/3})\). For \(q_e(G)\geq c/2\),
the probability of remaining unassigned is at most
\(e^{-cm/16}\leq J^{-1}\). Hence
\begin{equation}\label{eq:all-candidate-recurrence}
 \E[w(G^t)\mid H,\text{past probes}]
 \leq 2{\cal B}(H)+(\eps_0+J^{-1})w(G^{t-1}).
\end{equation}
The conditioning here does not include the final sample/live split.
The conceptual sets \(G^t\) contain both sample and live labels outside
\(H\), as in the definition of the round tests.

Set \(g_t=\E w(G^t)\) and
\(\delta=\eps_0+J^{-1}=O(J^{-1/3})\). Averaging
\eqref{eq:all-candidate-recurrence} and iterating gives
\[
 g_3\leq2\E{\cal B}(H)(1+\delta+\delta^2)+\delta^3g_0.
\]
By \eqref{eq:baseline}, \(\E{\cal B}(H)=O(W_1(w)/\kappa^2)\), and
\(g_0\leq3W_1(w)\) by \eqref{eq:Gweight}. Since \(\kappa^2=\Theta(J)\),
it follows that \(g_3=O(W_1(w)/J)\). In particular,
\(\E w(T\cap G^3)\leq g_3\).

Every missed target lies in one of the three assigned sets with no
passing selection trial or in \(T\cap G^3\), simultaneously for all
orders. The preceding bounds prove \cref{lem:tail}.
\hfill\(\square\)

\begin{proof}[Proof of \cref{thm:half}]
Use \eqref{eq:slack} on the ordinary candidates, and \cref{lem:tail}
on the tail candidates, which meet \eqref{eq:tail-span}. The two outputs
are disjoint and together use at most \(u-J+J=u\) copies. For each
order subtract both losses from \(w(T')\). By \cref{lem:medium,lem:tail}
the expected worst total loss is
\(O(W_{2u}(w)/\sqrt u)+O(W_1(w)/J)=O(W_{2u}(w)/\sqrt u)\).
Equation \eqref{eq:swap} completes the proof.
\end{proof}

\section{Implementation and sharpness}\label{sec:end}

\subsection{Information and running time}\label{sec:impl}
All results concern known finite labeled base matroids. The selectors
may query independence of arbitrary label sets and compare numerical
weights. We detail polynomial implementability of the one-sample and
secretary rules. The quantities \(q_e(G)\) are used only in the
analysis; the rule uses sample masks and independence queries.

For rational weights in binary, one can take every positive nonloop
when the available number of copies is at least \(n\). Otherwise
the relevant capacity parameters are at most \(n\). Dyadic exponents
of observed positive weights have magnitude bounded by the input bit
length. Ranks can be evaluated by greedy with the independence oracle.
We use standard polynomial-time submodular function minimization
\cite{Sch,IFF}. A largest maximizer of any of the supermodular objectives
above can be found by minimizing its negative, then testing for each
label whether forcing its inclusion preserves the minimum.
The union of all such maximizers is the largest one.
For \eqref{eq:union} and its contracted versions the objectives are also
submodular minimizations. These procedures give all sample greedy,
candidate and feasibility tests. For \eqref{eq:slack} it suffices to
minimize the prospective slack for each relevant \(h\).
Only finitely many indices matter. Above all sample and processed
prices and all shifts of the last nonempty \(H_g\), the slack is
constant in \(h\), and similarly below the first changes. For example,
when \(\operatorname{supp}(y)\) is nonempty, every \(t<\min_{e:y_e>0} y_e/r(E)\) has a largest maximizer that contains all of \(\operatorname{supp}(y)\), and for \(t>y(E)\) the largest maximizer is empty. The zero vector has empty maximizers
in our loopless convention. Thus the relevant indices can be enumerated
in polynomial time even as new prices arrive.

The paths in \eqref{eq:paths} need only \(O(n^2)\) coordinates and the
bins with marks, together with the queried bin. The number of masks
and colors is \(O(\log(2J))\) per label and the number of rounds is
three. Computations for earlier rounds can be stored, including the
round assignments of all marked labels. The constants in \eqref{eq:paramtrial}
are deliberately conservative. In a bounded parameter range one may
use the trivial rule as specified in the proofs. The probabilities of
the masks are rational. The conditional product law in \cref{sec:rounds}
can, for instance, be sampled by using conditional probabilities until
the first one and independent bits thereafter. Exact uniform random
integers with a fair-bit source require expected polynomial time.
The dyadic interval assignment for secretaries can use a multinomial
draw of interval sizes before seeing the permutation. Uniform times
of unbounded precision are unnecessary. These observations give a
polynomial number of oracle calls and expected polynomial bit complexity.
For arbitrary real weights the finite computations and comparisons
define measurable rules.

\subsection{Matching lower bounds}\label{sec:lower}
Take \(M\) to be rank one on \(2k\) nonloops, so that \(\U{k}\)
permits at most \(k\) labels.

\begin{proposition}\label[proposition]{prop:proplow}
Even with known distributions and a fixed order, there are instances
with expected reward at most
\((1-\Omega(k^{-1/2}))\E W_k(V)\) for every online rule.
\end{proposition}
\begin{proof}
First reveal \(k\) deterministic ones and then \(k\) independent values
equal to two or zero with probability \(1/2\) each. Let \(X\) count the
twos and \(t\) the ones taken. Conditional on \(t\), the law of \(X\)
is still \(\operatorname{Bin}(k,1/2)\). The offline value is \(k+X\),
and the rule gets at most \(t+2\min(X,k-t)\). Regret is at least
\(|X-(k-t)|\), whose expectation is minimized at a median, in particular
at \(k/2\). For \(Y=X-k/2\), \(\E Y^2=k/4\) and
\(\E Y^4=(3k^2-2k)/16\). The second moment bound on \(Y^2\) gives
\(\PP(|Y|\ge\sqrt{k/8})\ge1/12\). Divide the resulting
\(\Omega(\sqrt k)\) loss by the expected optimum \(3k/2\).
\end{proof}

\begin{proposition}\label[proposition]{prop:seclow}
For every online secretary rule and every sufficiently large \(k\)
there is a deterministic weight vector for which its ratio is at most
\(1-\Omega(k^{-1/2})\).
\end{proposition}
\begin{proof}
Give the \(2k\) labels independent weights with
\(\PP(w=2)=1/2\), \(\PP(w=1)=1/(4\sqrt k)\) and the remaining
mass at zero. This distribution is used only to find a fixed hard
vector. In the first and second halves of a random permutation let
\(X_1,X_2\) count twos and \(M_1,M_2\) count ones.
With probability bounded below by a positive constant,
\[
 |X_1-k/2|\le\sqrt k/2,\qquad
                 \sqrt k/8\le M_1\le\sqrt k/2 .
\]
This follows from the binomial central limit theorem for \(X_1\) and
Chebyshev's inequality for \(M_1\), whose variance is at most \(\sqrt k/4\).
Condition on such a first half, including labels and decisions. There
are still \(k\) independent draws. Each of the following events has
conditional probability bounded below by an absolute positive constant:
\[
 X_2\ge k/2+\sqrt k,\qquad
 \{X_2\le k/2-2\sqrt k,\ M_2\le\sqrt k/2\}.
\]
Use the same central limit and Chebyshev bounds. In the first event
at least \(k\) twos occur, so every accepted first-half one costs at
least one unit. In the second event all positive labels fit, so every
rejected first-half one costs one unit. If \(t\) first-half ones were
taken, conditional expected regret is at least a constant times
\(t+(M_1-t)\). Averaging gives \(\Omega(\sqrt k)\) regret.
Some deterministic vector has at least this expected regret over
the order and the rule's seed. Its optimum is at most \(2k\).
\end{proof}

The two lower bounds concern the offline benchmark and therefore
also preclude a smaller order of loss for the stronger prophet benchmark.
They determine the exponent of the error. The optimal leading constants
and rules with small finite-capacity losses remain open.

\appendix
\section{Proof of the safety estimate}\label[appendix]{app:guard}

We give the reverse exposure proof of \cref{lem:safe}, adapting the
certificate and hybrid transition arguments of \cite[Section 4]{OAI}.
The common rates of guard and test marks may be arbitrarily small.
We use just one price class. Condition on all density marks, so the maps
and activation coordinates are fixed, and on \(e\in Z\) in the focal
bin \(i\). All guard marks and lower test marks retain their product laws.

\subsection{An elementary certificate inequality}
An increasing event \(\mathcal A\) on a set of independent bits holds
whenever the set of positive bits contains a positive certificate, that
is, a set which itself belongs to \(\mathcal A\).

\begin{lemma}\label[lemma]{lem:disjoint}
Suppose \(\mathcal A\) has failure probability \(\delta>0\).
An adaptive procedure queries each bit at most once. It groups queries
into a bounded number of successive blocks, starting and ending each
using only the current transcript and any independent seed. The expected
number of blocks whose own positive answers certify \(\mathcal A\)
is at most \(\log(1/\delta)\).
\end{lemma}
\begin{proof}
Fix the seed. Let \(V\) be the remaining coordinates, \(I\) the positive
answers in the current block. Write \(p_I(V)\) for the failure probability
when the coordinates in \(V\) are fresh, \(I\) is set to one and all
others are zero. Write \(p(V)=p_\varnothing(V)\).
The ratio \(z=p_I(V)/p(V)\) belongs to \([0,1]\), since
\(p(V)\ge\delta\). It starts at one in a block and ends at zero
if that block supplies a certificate.

For the next query \(f\) put \(V'=V\bs\{f\}\). Conditional on the
transcript, unqueried bits still have their product distribution.
Conditioning on the answer gives
\[
 \E[z-z'\mid\text{transcript}]
     =z\left(1-\frac{p(V)}{p(V')}\right)
     \le \log p(V')-\log p(V).
\]
Here \(p(V')\ge p(V)\) by monotonicity. The net decrease of the ratio
in each block dominates its certificate indicator. Sum the displayed
bound over all queries. The ratio resets at block boundaries but
the log probabilities telescope from \(\log\delta\) to at most zero.
\end{proof}

\subsection{Exposing the path backwards}
Only the bins through \(i\) are needed. Write \(Q_{j,t}\) for \(Q_j\)
when \(t\ge a_j\) and for the identity on flats otherwise.
For \(t<0\), an input vector of later flats \(S=(S_j)_{j\le i}\) and
guard bits \(z\), define \(\Phi_t(z,S)\) by proceeding through the bins
in increasing order, starting at \(F_{\rm init}(t)\). In each bin calculate
\begin{equation}\label{eq:reverse}
  N_j=Q_{j,t}(A_{\rm prev}),\qquad
  A_j=\cl\bigl(N_j+\{f\in G_j\cap S_j:z_f=1\}\bigr).
\end{equation}
The output is the vector \((N_j)_{j\le i}\).
This transition increases with the bits,
the input coordinates, and \(t\), because the maps are extensive and
monotone.

Starting at \(X_j(0)=E\), use \(S_j=X_j(t+1)\) and the original guard
bits in \eqref{eq:reverse}. The output is \(X_j(t)\) by \eqref{eq:paths}.
For an actual input we have \(N_j\subseteq S_j\) for every possible
assignment of the current guard bits. Indeed the preceding output
\(A_{\rm prev}\) is contained in the preceding later path
\(F_{<j}(t+1)\) by induction, so \(N_j\subseteq X_j(t+1)\);
the guards adjoined then also lie in \(X_j(t+1)\).
To compute \(A_j\), only query the bits on
\[
                G_j\cap(S_j\bs N_j).
\]
The remaining additions are already in \(N_j\). This domain is known
before those bits are read. The domains shrink from step to step, and
different bins are disjoint. Thus each bit is queried at most once.

Let \(\mathcal H_b\) be the transcript just before computing coordinate
\(b-1\) from \(b\). The unqueried bits on
\(\bigcup_{j\le i}G_j\cap X_j(b)\) are fresh independent bits.
For a fixed label \(e\) currently belonging to \(X_i(b)\), set
\[
 p_b=\PP(e\notin X_i(b-1)\mid\mathcal H_b),
\]
and put \(p_b=0\) after its exit.
Before exit, these probabilities are nondecreasing as we compute
backwards. One can evaluate the successive transition probabilities
using a common fresh vector on all bins. Both inputs and the time
coordinate decrease, so the later computed output is contained
in the earlier one for each such vector.

\subsection{The exit probability at the exit step}
Suppose \(e\notin Q_i(\varnothing)\), so its exit occurs at a coordinate
\(b\ge a_i+2\). Put \(\eta=2^{-12}\).
We claim that the chance of exiting when \(p_b<\eta\) is less than
\(1/2\). Consider pre-exit steps with \(p_b\in[p,2p)\). They form one
contiguous block, possibly empty. Condition on the transcript at first
entry, with time \(t_0\) for the next transition and input \(S^0\).
On the still unqueried bits fix the increasing event
\[
               \mathcal A=\{e\in (\Phi_{t_0}(z,S^0))_i\}.
\]
It has failure probability at least \(p\). Each step in the block which
does not exit certifies this same event by its own positive queries.
Fix the step's actual input and set every bit other than its queried
positives to zero. The output is unchanged by induction in
\eqref{eq:reverse}, since omitted additions were already spanned. The
larger input \(S^0\) and time \(t_0\) can only enlarge this output.

Apply \cref{lem:disjoint} with each such step as one query block.
There are in expectation at most \(\log(1/p)\) non-exit steps and
at most one exit step. Since membership in the probability band is
decided before a transition, the chance of exiting in this band is
at most \(2p(1+\log(1/p))\). This holds also after averaging over
entry transcripts and allowing no entry. Summing with \(p=2^{-j-1}\),
\(j\ge12\), gives
\[
 \sum_{j\ge12}2^{-j}\bigl(1+(j+1)\log 2\bigr)<1/2 .
\]
An exit at conditional probability zero has probability zero.
It follows that
\begin{equation}\label{eq:hazard}
 \sum_{b=a_i+2}^{0}\E\bigl[\ind_{\{e\in X_i(b)\}}p_b^2\bigr]
 \ \ge\ \eta/2.
\end{equation}
Indeed, on steps with \(p_b\ge\eta\) use \(p_b^2\ge\eta p_b\) and
sum the exit probabilities.

\subsection{Replacing queried guards by tests}
Fix \(b\) and expose the ordinary step from \(b\) to \(b-1\).
Repeat the transition from the \emph{same} input for analysis. In every
lower bin \(j<i\), use the original guard bits on
\(G_j\cap X_j(b-1)\), and use the test bits on
\(G_j\cap(X_j(b)\bs X_j(b-1))\).
The focal output \(N_i\) is computed before adjoining the focal guards,
so no bits in bin \(i\) are needed for this output.
Conditional on the completed ordinary transcript, the retained guard
bits are unqueried and all lower test bits are independent of it.
Thus this hybrid transition has exactly the original conditional law
given \(\mathcal H_b\), even after the ordinary outcome has been revealed.
On \(e\in X_i(b)\) the probability conditional on \(\mathcal H_b\)
of exit from both outputs is \(p_b^2\).

Let \(\widetilde N_i\) be the hybrid output at the focal bin.
We have the deterministic containment
\begin{equation}\label{eq:hybridcontain}
 \widetilde N_i\ \supseteq\
         Q_i(F_{<i}(b-2)+K_b)=V_b.
\end{equation}
In fact the incoming hybrid flat in each lower bin contains the
ordinary incoming flat at \(b-2\). Monotonicity then ensures its nominal
output contains \(X_j(b-2)\). The retained bits include all guards used
at \(b-2\), which are precisely the guards in \(G_j\cap X_j(b-1)\).
The substituted bits add the tested members of bin \(j\) born at \(b\).
All previous additions are preserved. Induction proves the claim at
bin \(i\) since \(Q_{i,b-1}=Q_i\). This containment holds regardless of
the later computation of coordinate \(b-2\).

An ordinary exit means \(b(e)=b\), and a simultaneous hybrid exit gives
\(e\notin V_b\) by \eqref{eq:hybridcontain}. The ordinary exits are
disjoint over \(b\). Their simultaneous-exit probabilities sum to at
least \(\eta/2\) by \eqref{eq:hazard}. This proves \cref{lem:safe}
with \(c=\eta/2\). \hfill\(\square\)

\section{Counting marked pivots}\label[appendix]{app:pivot}

This counting argument is used because a price bin may contain many
auxiliary occurrences for each label.

\begin{lemma}\label[lemma]{lem:pivots}
Let \(V\) be a set of \(N\) nonloops. Fix a list of old label occurrences
spanning \(E\), in a fixed order and each marked zero or one.
Fix also a collection of at most \(t\) movable occurrences.
Every movable occurrence has its underlying label in \(V\).
Insert the latter in any order and positions with arbitrary binary marks.
Repetitions of a label are permitted as separate occurrences. For each
\(f\in V\) record the mark of the first occurrence after which the prefix
spans \(f\). The number of different vectors so obtained is at most
\[
             4^t\left(\sum_{j=0}^{\min(t,N)}\binom Nj\right)^2 .
\]
\end{lemma}
\begin{proof}
Delete any old occurrence already spanned by its old predecessors.
Such a deletion preserves all prefix spans at the other occurrences
under every interleaving. The remaining old list is a basis in order,
say \(b_1,\ldots,b_r\), with prefixes \(B_j\).
Let \(A\subseteq V\) be the set of labels used by the movable
occurrences. For each \(j\),
\[
 r(A\mid B_{j-1})-r(A\mid B_j)
     =1-r(\{b_j\}\mid B_{j-1}+A)\in\{0,1\}.
\]
The sum is \(r(A)\le |A|\le t\). If the difference is zero then
\(b_j\notin\cl(B_{j-1}+A)\), so \(b_j\) is retained by greedy in every
interleaving. Thus only the at most \(t\) slots with difference one can
be omitted. For fixed \(A\), there are at most \(2^t\) choices of
omitted old slots and \(2^t\) choices of retained movable occurrences.
There are at most \(\sum_{j=0}^{\min(t,N)}\binom Nj\) choices for \(A\).
Thus the retained basis has at most
\(4^t\sum_{j=0}^{\min(t,N)}\binom Nj\) possible sets of occurrences.

Fix this basis \(I\) as a set of occurrences. For any \(f\in V\) there is
a unique minimal nonempty subset \(I_f\subseteq I\) spanning \(f\).
Indeed if \(U,V'\subseteq I\) both span \(f\), submodularity on
\(U+f,V'+f\) and independence of their union without \(f\) give
\(r((U\cap V')+f)=|U\cap V'|\).
Greedy's retained prefix has the full prefix span, so the recorded
occurrence for \(f\) is the last one of \(I_f\).

Give retained old occurrences fixed absolute scores
\(2^{t+1},2^{2(t+1)},\ldots\) in order, with positive sign for mark one
and negative for mark zero. Give retained movable occurrences distinct
unused powers of two in absolute value, with the appropriate signs,
in the gaps corresponding to the interleaving. There is room in every
gap, including before the first score and after the last.
The sign of the sum over \(I_f\) is the sign of its last occurrence,
since the largest power dominates all earlier ones.

Treat the movable scores as at most \(t\) real variables.
There are \(N\) affine functions whose strict signs therefore encode the
recorded vector. The number of strict sign patterns in dimension \(t\)
is at most \(\sum_{j\le t}\binom Nj\). To see this, adding the last
hyperplane splits at most as many open cells as there are cells of the
arrangement restricted to that hyperplane. This gives the recurrence
\(R(N,t)\le R(N-1,t)+R(N-1,t-1)\) with boundary values at most one
for \(N=0\) or \(t=0\). Constant functions or coincident hyperplanes
do not increase this bound. Multiplication by the number of possible
retained bases proves the lemma.
\end{proof}

\section*{Acknowledgments and AI Use Disclosure}
OpenAI ChatGPT (Codex) was used to explore possible proof approaches, check the mathematical proofs, and edit the language.

\bibliography{references}
\end{document}